\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1.12in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Mingon Kim},pdftitle={Certified interlacing for 2950 complete split graph pairs},pdflang={en}}
\newtheorem{theorem}{Theorem}\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ii}{\mathrm i}
\title{Certified interlacing for 2,950 complete split graph pairs}
\author{Mingon Kim\\[2pt]\small Independent researcher, Busan, Republic of Korea}
\date{December 13, 2026}
\begin{document}
\maketitle
\begin{abstract}
K\"olbl asked whether adding a singleton part to $K_{1^k,n}$ preserves
strict alternation of the Ehrhart zeros on the canonical line. We give
rational isolating certificates for 2,950 pairs, covering
$1\le n<k\le64$, 134 diagonal pairs through $512$, and all pairs with
$2\le n\le16$ and $k+n-1<\max(64+n,n^2)$. A Lean proof establishes splitting, simplicity
and the alternating order for the explicit Ehrhart polynomials.
For 101 associated phase polynomials we certify a lower bound on the
whole real axis and give a uniform tolerance for coefficient errors.
A rational evaluation at $n=256$ rules out a one-quarter phase bound
at a pair with strict interlacing. We also verify 1,800 strict
forward-difference inequalities for thirty rational sequences arising
at the end of the finite range.
\end{abstract}

\section{The polynomials and the finite theorem}
For a graph $G$ on $N$ vertices consider
$P_G=\operatorname{conv}\{\pm(e_i-e_j):ij\in E(G)\}$. Its Ehrhart
polynomial interpolates $|qP_G\cap\mathbb Z^N|$ for integers $q\ge0$.
Write $S(k,n)=K_{1^k,n}$, with $k,n\ge1$, and let $E_{k,n}$ denote this
polynomial. Our question concerns the addition of one singleton part in
the final sentence of K\"olbl's Conjecture 4.8 \cite{K}. The canonical
line is $\mathcal C=-1/2+\ii\mathbb R$. We write $E\prec F$ when both
have only simple zeros on $\mathcal C$, ordered strictly alternately,
with the two extremes belonging to $F$.

\begin{theorem}\label{finite}
Put $D_n=\max(64+n,n^2)$. Then $E_{k,n}\prec E_{k+1,n}$
whenever at least one of the following holds.
\begin{align*}
 &1\le n<k\le64,\\
 &k=n\in\{1,\ldots,128\}\cup\{160,192,256,320,400,512\},\\
 &2\le n\le16,\qquad 1\le k,\qquad k+n-1<D_n.
\end{align*}
\end{theorem}
The first two ranges give the 2,150 pairs of the first version. The
third gives 1,640 pairs, 840 of which belong to the first two ranges.
For example, at $n=16$ the third range tests every $1\le k\le240$. For
$k=n=512$ the two degrees are $1023$ and $1024$. The theorem makes no
inference about an unlisted pair. Counterexamples to more general
multipartite-graph conjectures in \cite{Z,D} have several nonsingleton
parts.

Here is the explicit input to the formalization. Put $r=k-1$, $d=r+n$,
$h=\min(r,\lfloor d/2\rfloor)$, and extend binomial coefficients by
zero outside their natural range. The gamma coefficients are
\begin{equation}\label{gamma}
 \gamma_j=\binom{2j}{j}\sum_{b=0}^j\binom nb\binom r{2j-b}.
\end{equation}
The graph interpretation uses the published suspension and matching
formulas of Ohsugi--Tsuchiya \cite{OT1,OT2}. Remove one singleton
vertex. Among a chosen $2j$ vertices, color $j$ on each side. Mark the
vertices in the nonsingleton part and let $A,B$ be the two sets of
marked vertices by color. In a perfect matching the image of $A$ must
avoid $B$. Conversely, if $|A|+|B|\le j$, a subset in $A$ has enough
neighbors in the complement of $B$, and a subset containing an
unmarked vertex has every opposite-color vertex as a neighbor. Hall's
theorem gives a perfect matching. Thus a chosen set contributes exactly
when its marked count $b$ is at most $j$, independently of the balanced
coloring. There are $\binom{2j}{j}$ colorings and
$\binom nb\binom r{2j-b}$ selections for each $b$. The star case
has $(1+t)^d$ as its Ehrhart numerator. In Lean,
\texttt{perfect\_matching\_iff} and \texttt{gamma\_is\_support\_count}
prove the matching criterion and the support count for all $r,n,j$.
The cited general suspension theorem supplies the geometric input.

Let $C_m$ be the cross-polytope Ehrhart polynomial. As in \cite{HKM,K},
its first values are $1,2z+1$ and
$(m+1)C_{m+1}=(2z+1)C_m+mC_{m-1}$. The usual gamma expansion in the
cross-polynomial basis reads
\[
 E_{k,n}(z)=\sum_{j=0}^h\frac{\gamma_j}{4^j}
              \sum_{i=0}^j(-1)^i\binom ji C_{d-2i}(z).
\]
Equivalently, write the Ehrhart series in gamma form and substitute
$4t=(1+t)^2-(1-t)^2$ in its numerator. The binomial step after clearing the common Ehrhart denominator is
proved over every commutative ring in
\texttt{GammaNumerator.series\_transform}. The formal definition
\texttt{ehrhart} uses this finite expression with the two sums
interchanged. With $z(y)=(-1+\ii y)/2$, the rotated cross polynomials
$P_m=m!\ii^{-m}C_m(z(y))$ start with $1,y$ and satisfy
$P_{m+1}=yP_m-m^2P_{m-1}$. The polynomial checked at the interval
endpoints is
\begin{equation}\label{rotation}
 4^r d!\ii^{-d}E_{k,n}(z(y))
 =\sum_{i=0}^h\frac{d!}{(d-2i)!}
   \left(\sum_{j=0}^h4^{r-j}\binom ji\gamma_j\right)P_{d-2i}(y).
\end{equation}
\texttt{split\_rotation} proves this identity for \emph{every complex}
$y$. Thus a zero off the real $y$-axis would be detected by the
splitting test.

\begin{proof}[Proof of Theorem \ref{finite}]
For each pair we give $2d+1$ ordered open intervals with dyadic
endpoints. If the denominator is $D$, the checker rescales a
coefficient list $a_0,\ldots,a_s$ to $a_jD^{s-j}$ and evaluates at
integer numerators. Thus a sign is checked by integer arithmetic.
Successive intervals are disjoint, may meet at an endpoint, and
alternately bracket a sign change of the larger and smaller polynomials
in \eqref{rotation}. The intermediate value theorem provides a strictly
ordered list of roots. The degree bounds are $d+1$ and $d$ and both
polynomials are nonzero at the tested endpoints. The multisets of all
real roots therefore equal precisely the two lists, and each
polynomial splits over $\mathbb R$. This also proves simplicity.
The affine change $y\mapsto z(y)$ preserves the order of the imaginary
coordinates. In the original complex polynomial ring,
\texttt{original\_roots\_in\_range} and \texttt{Revision.original\_prefix}
give both root multisets with multiplicities after this change of variable.

The formal declarations \texttt{check\_sound} and
\texttt{canonical\_pair} prove these deductions for arbitrary valid
input. The inequalities and list membership for the entire stated
domain are checked in \texttt{canonical\_below} and
\texttt{canonical\_diagonal} together with \texttt{Revision.prefix}.
The 800 additional pairs have 192,176 root occurrences.
The combined count is 492,490, with a polynomial counted again
when it occurs in another pair. The declaration \texttt{Revision.census}
checks both counts.
\end{proof}

\section{A lower bound stable under coefficient perturbations}
In a transfer computation the following explicitly normalized
polynomials arise. We state the bound directly in terms of them. Put
\[
 M_r(w)=\sum_{j=0}^r
 \binom{2j}{j}\binom rj4^{r-j}\frac{r!}{j!}
 \prod_{a=0}^{j-1}(w-(2a+1)),\qquad
 W_r(y^2)=\Re\bigl(M_{r+1}(\ii y)\overline{M_r(\ii y)}\bigr).
\]
\begin{theorem}\label{phase}
If $0\le r\le100$, then $W_r(u)>(1+u)^r$ for every real $u\ge0$.
In particular $W_r(u)+\sum_{j=0}^r e_j u^j>0$ throughout this
half-line whenever all real coefficients $e_j\ge-1$.
\end{theorem}
\begin{proof}
Separate the real and imaginary coefficients of $M_r(\ii y)$, keeping
the factor $y$ outside the imaginary part. This gives an integer
polynomial in $u=y^2$ for the real inner product. Subtract the
binomial polynomial $(1+u)^r$. For an integer polynomial with positive
constant term and remaining coefficients nonnegative, positivity
on $[0,\infty)$ is immediate. If this test fails, apply it recursively
after substituting $u=t/(2+t)$ and $u=1+2t$, clearing the positive
denominators. These substitutions cover the entire half-line including
the common boundary $u=1$ via the second branch. At depth at most 15
the test succeeds for every $r$ in the stated range. Lean proves the
semantics of the complex parts, sums, products, substitutions and
leaves. The declaration \texttt{PhaseMargin.margin} applies the test to the displayed
binomial sum. The coefficient conclusion follows from
$\sum_{j=0}^r u^j\le(1+u)^r$. The consequence for any sequence of
coefficient errors converging to zero is formalized as
\texttt{PhaseMargin.eventually\_positive}.
One can replace convergence of the individual coefficients by
convergence of the error polynomial to zero at any $r+1$ distinct
fixed real numbers. Indeed the vector of coefficients is the inverse
Vandermonde matrix applied to the vector of these values. Each
coefficient is a fixed finite linear combination of quantities tending
to zero. This implication and the resulting eventual positivity on the
entire half-line are proved in
\texttt{PhaseInterpolation.positive\_from\_samples}.
\end{proof}

\section{A rational obstruction to a stronger phase bound}
For the balanced pair set $d=2n-1$, and let $A_m$ be the Ehrhart
polynomial of the complete graph on $m+1$ vertices. In the variable
$w=2z+1$ define $H(w)=E_{n,n}(z)+E_{n+1,n}(z)$,
$H_0(w)=A_d(z)+A_{d+1}(z)$ and
$Q_n(y)=\Re(H(\ii y)\overline{H_0(\ii y)})/|H_0(\ii y)|^2$
when the denominator is positive.
\begin{proposition}\label{quarter}
At $n=256$ and $y^2=536868739/2173$ one has
\[
 0.246517172<Q_{256}(y)<0.246517173 .
\]
In particular $1/8<Q_{256}(y)<1/4$, and this graph pair satisfies
strict interlacing.
\end{proposition}
\begin{proof}
Set $u=y^2$. In degree $j$ remove the factor $\ii^jy^{j\bmod2}$ from
$C_j(z(y))$ and $A_j(z(y))$. The resulting rational recurrences
\cite{HKM} start with $c_0=c_1=a_0=a_1=1$ and satisfy
\[
 (j+1)c_{j+1}=\eta_jc_j-jc_{j-1},\qquad
 (j+1)^2a_{j+1}=(2j+1)\eta_ja_j-j^2a_{j-1},\qquad
 \eta_j=\begin{cases}u&j\text{ odd},\\1&j\text{ even}.\end{cases}
\]
Let $f,g$ be the split values with the same factors removed, in degrees
$d,d+1$, obtained by the binomial sum of the $c_{d-2i}$ with weights
$\gamma_j4^{-j}\binom ji$ in their respective degrees. The real inner
product and the reference norm then give
$Q_n=(uf a_d+g a_{d+1})/(ua_d^2+a_{d+1}^2)$.
\texttt{BalancedWitness.rational\_obstruction} checks the two strict
comparisons after multiplication by the positive denominator.
There is a second route directly from \eqref{rotation}. Horner
evaluation modulo $y^2-536868739/2173$ writes each of the four
rotated polynomials as $p+qy$ with $p,q\in\mathbb Q$. For the reference
polynomials use $A_m=E_{m,1}$, since all $m+1$ parts then have size
one. Restoring the scale and powers of $\ii$ gives the real inner
product and squared norm above. The declaration
\texttt{WitnessGeometry.graph\_phase} proves both strict inequalities
for the resulting complex graph sums for either sign of $y$.
Theorem~\ref{finite} gives the last assertion independently by
isolating 1,023 roots.
\end{proof}

\section{Exact tests at the end of the finite range}\label{tests}
For each $2\le n\le16$ the finite check stops at $d=D_n-1$.
We record a separate arithmetic result starting at $D_n$. It concerns
two lists of rational numbers per $n$. They arise by testing the
squared error from the complete graph against a finite Legendre
expansion. The result below concerns those lists and their polynomial
extensions. It makes explicit what would still be needed to infer
interlacing outside Theorem~\ref{finite}.

Set $L=2n+4$. For $d\ge D_n$ and $1\le j<n$ let
\[
 a_j=\frac{(-1)^{j+1}}{4^j}\binom{2j}{j}
 \sum_{b=j+1}^{\min(n,2j)}\binom nb\binom{d-n}{2j-b},
 \qquad T(x,j)=\frac{2^jj!}{\prod_{i=0}^j(x+1-2i)}.
\]
The inner sum counts the supports excluded in \eqref{gamma}.
Define the following finite sums, with $j,j'$ running from $1$ to $n-1$,
\[
 I=\sum_{j,j'}a_ja_{j'}T(2d,j+j'),\quad J_s=\sum_j a_j T(d+s,j),\quad
 u_\ell=2^{-\ell}\sum_{i=0}^{\lfloor\ell/2\rfloor}
 (-1)^i\binom\ell i\binom{2\ell-2i}{\ell}J_{\ell-2i}.
\]
Put $B_j=j^4/(4j^2-1)$, $g_j=B_{j+1}-B_j$ and
$V=(2d+3)(B_{d+1}+B_{d+2})$. For $e=0,1$ define
\[
 S_e^*=\frac I{g_L}+
 \sum_{i=0}^{n+1}\left(\frac1{g_{2i+e}}-\frac1{g_L}\right)
 (4i+2e+1)u_{2i+e}^2.
\]
Each branch is evaluated at every consecutive integer, including the
opposite parity. With $d=D_n+v$ set
\begin{align*}
 Q&=\prod_{i=0}^{2n-2}(2d+1-2i),&
 R_e&=\prod_{i=0}^{2n}(d+e+1+2i-2(n-1)),\\
 U&=(4(d+1)^2-1)(4(d+2)^2-1),&
 F_{n,e}(v)&=Q R_e^2 U(1-VS_e^*).
\end{align*}
\begin{theorem}\label{diff}
For each $2\le n\le16$ and $e\in\{0,1\}$, all initial forward
differences $\Delta^j F_{n,e}(0)$ are strictly positive for
$0\le j\le6n+5$, where $\Delta f(v)=f(v+1)-f(v)$.
If a rational polynomial of degree at most $6n+5$ represents
$F_{n,e}$ on the nonnegative integers, then $F_{n,e}(v)>0$ on all
these integers.
\end{theorem}
\begin{proof}
For each branch form the list of values at $v=0,\ldots,6n+5$.
Check the first entry and replace each adjacent pair $(x,y)$ with
$y-x$ until the list is empty. The declaration
\texttt{EnergyRays.all\_checks} evaluates the rational formulas and
verifies all 1,800 strict inequalities. For a polynomial the conclusion
follows by induction on the degree bound. In degree zero use its value
at zero. For the induction step the leading terms cancel in
$p(X+1)-p(X)$, whose initial differences are the remaining tests.
By induction every step is positive. Since $p(0)>0$, every subsequent
value is positive as well. This is \texttt{NewtonPos.positive}, applied
in \texttt{EnergyRays.ray}.
\end{proof}
The polynomial representation is an explicit hypothesis of the
formal implication. A proof of interlacing along a whole ray would
also have to relate the error bound to the two Ehrhart polynomials
uniformly on the canonical line. We make no such claim in this
certified version.

\paragraph{Reproducibility and contributions.}
The accompanying archive at
\href{https://aixiv.online/abs/2612.04092}{aiXiv 2612.04092}
(version 2) contains the certificates and proof sources. It pins Lean and mathlib to v4.19.0. The generic
proofs use the standard mathlib axioms. The large finite tests use
\texttt{native\_decide}, which additionally trusts Lean's native
evaluation primitive \texttt{Lean.ofReduceBool}. The general geometric
formulas cited above are inputs from the literature. The formal
theorems start at the stated coefficient and cross-polynomial formulas.
Mingon Kim directed the research. OpenAI Codex developed the proofs and
computations, wrote the Lean code and drafted the manuscript.

\end{document}